\documentclass[11pt,letterpaper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\graphicspath{{./}{figures/}}
\usepackage{geometry}
\usepackage{float}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfgentounicode
  \input glyphtounicode.tex
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}[section]
\newcommand{\paperfigure}[4]{%
  \begin{figure}[H]
    \centering
    \includegraphics[width=#2]{fig#1.png}
    \caption{#3}\label{#4}
  \end{figure}%
}

\title{Dynamic list coloring of 2-IC-planar graphs}
\author{Can Wang\thanks{Email: 2029961235@qq.com.}\\[1.3em]
{\normalsize School of Mathematical Sciences, Nanjing Normal University, Nanjing, China}}
\date{}
\hypersetup{pdftitle={Dynamic list coloring of 2-IC-planar graphs},pdfauthor={Can Wang}}

\begin{document}
\maketitle

\begin{abstract}
A graph is $t$-IC-planar if it admits a 1-planar drawing in which each vertex is incident
with at most $t$ crossed edges. A dynamic coloring of a graph is a proper vertex coloring such
that the neighbors of every vertex of degree at least two receive at least two distinct colors. A
graph is dynamically $k$-choosable if it admits a dynamic coloring from every list assignment
with at least $k$ colors at each vertex. In this paper, we prove that every 2-IC-planar graph
is dynamically 8-choosable by constructing a 7-degenerate auxiliary graph.

\end{abstract}

\section{Introduction}
All graphs considered in this paper are finite and simple. For a graph $G$, let $V(G)$, $E(G)$ and
$\delta(G)$ denote its vertex set, edge set and minimum degree, respectively. For a vertex $v\in V(G)$, let
$N_G(v)$ and $d_G(v)$ denote its neighborhood and degree, respectively. The subscript $G$ is omitted
when there is no ambiguity. A vertex of degree $k$ (at least $k$, at most $k$, resp.) is called a
$k$-vertex ($k^+$-vertex, $k^-$-vertex, resp.).

A proper $k$-coloring of $G$ is a mapping $\varphi:V(G)\to\{1,2,\ldots,k\}$ such that $\varphi(u)\ne\varphi(v)$ for
every $uv\in E(G)$. A proper coloring $\varphi$ of $G$ is called \emph{dynamic} if $|\varphi(N_G(v))|\ge\min\{2,d_G(v)\}$
for each $v\in V(G)$. The dynamic chromatic number of $G$, denoted by $\chi_d(G)$, is the least $k$ for
which $G$ has a dynamic $k$-coloring.

A list assignment $L$ of $G$ assigns a set $L(v)$ of colors to each vertex $v$. A dynamic $L$-coloring
of $G$ is a dynamic coloring $\varphi$ such that $\varphi(v)\in L(v)$ for all $v\in V(G)$. If $G$ admits a dynamic
$L$-coloring for every list assignment $L$ satisfying $|L(v)|\ge k$ for each $v\in V(G)$, then $G$ is said to
be dynamically $k$-choosable. The dynamic list chromatic number $\chi_{dl}(G)$ is the least such integer
$k$. Clearly, $\chi_d(G)\le\chi_{dl}(G)$.

A graph is 1-planar if it can be drawn in the plane so that each edge is crossed at most
once. For a positive integer $t$, a graph is $t$-IC-planar if it has a 1-planar drawing in which each
vertex is incident with at most $t$ crossed edges. In particular, 1-IC-planar graphs are precisely
the IC-planar graphs.

Hu et al.~\cite{hu2025} proved that every IC-planar graph is dynamically 6-colorable and that this
bound is sharp. Recently, Wei et al.~\cite{wei2026} showed that every 3-IC-planar graph is dynamically
9-choosable. Let $\mathcal C_2$ denote the class of 2-IC-planar graphs. Since the class of IC-planar graphs
is contained in $\mathcal C_2$, which in turn is contained in the class of 3-IC-planar graphs, these results
imply that
\[
6\le\max_{G\in\mathcal C_2}\chi_d(G)\le\max_{G\in\mathcal C_2}\chi_{dl}(G)\le9.
\]
In this paper, we improve the upper bound for the dynamic list chromatic number of 2-IC-planar
graphs. Our main result is as follows.

\begin{theorem}\label{thm:main}
Every 2-IC-planar graph is dynamically 8-choosable.
\end{theorem}

\section{Proof of Theorem~\ref{thm:main}}
Suppose to the contrary that Theorem~\ref{thm:main} is false. Let $G$ be a 2-IC-planar graph that is not
dynamically 8-choosable such that $\sigma(G):=|V(G)|+|E(G)|$ is as small as possible. Fix a list
assignment $L$ of $G$ with $|L(v)|\ge8$ for each $v\in V(G)$ for which $G$ has no dynamic $L$-coloring.
Since every subgraph of a 2-IC-planar graph is 2-IC-planar, any proper subgraph of $G$ admits a
dynamic coloring from the restriction of $L$ to its vertex set.

Fix a 2-IC-planar drawing of $G$ with the minimum number of crossings. We assume the
usual convention that edges are simple arcs and crossings occur only between the interiors of
two edges. Any two crossing edges have four distinct endpoints. Indeed, if two edges with a
common endpoint cross, neither edge has another crossing. Interchanging the two portions from
their common endpoint to the crossing and smoothing the arcs removes this crossing without
introducing a new one. The resulting drawing is still 2-IC-planar, which contradicts the choice
of the drawing.

\subsection{Structural properties of \texorpdfstring{$G$}{G}}
\begin{lemma}\label{lem:struct}
The graph $G$ is connected, $\delta(G)\ge2$, and $G$ contains no two adjacent 2-vertices.
\end{lemma}
\begin{proof}
If $G$ is disconnected, each of its components has a dynamic $L$-coloring by minimality.
Combining these colorings gives a dynamic $L$-coloring of $G$, a contradiction. If $G$ has an isolated
vertex, then a dynamic coloring of the graph obtained by deleting that vertex can be extended
by using any color from its list.

Suppose that $v$ is a 1-vertex with a unique neighbor $u$. By the minimality of $G$, $G-v$ admits
a dynamic $L$-coloring $\varphi$. If $d(u)=2$, let $u'$ be the other neighbor of $u$, and color $v$ with a color
in $L(v)\setminus\{\varphi(u),\varphi(u')\}$. Otherwise, use a color in $L(v)\setminus\{\varphi(u)\}$. When $d(u)\ge3$, $u$ already sees
two distinct colors in $G-v$. In either case the resulting coloring is a dynamic $L$-coloring of $G$,
a contradiction.

It remains to show that $G$ contains no two adjacent 2-vertices. Suppose that $u$ and $v$
are adjacent 2-vertices with $N(u)=\{a,v\}$ and $N(v)=\{u,b\}$, as illustrated in Fig.~\ref{fig:reducible}. Let
$G'=G-\{u,v\}$. By minimality, $G'$ has a dynamic $L$-coloring $\varphi$.

If $a=b$, color $u$ and $v$ successively with two distinct colors in their respective lists, both
different from $\varphi(a)$. These three vertices satisfy the dynamic condition; in particular, $a$ sees the
distinct colors of $u$ and $v$.

Suppose instead that $a\ne b$. Since $\delta(G)\ge2$, we may choose
\[
a'\in N(a)\setminus\{u\},\qquad b'\in N(b)\setminus\{v\}.
\]
Both $a'$ and $b'$ belong to $V(G')$. Color $u$ and then $v$ with colors from the sets
\begin{gather*}
L(u)\setminus\{\varphi(a),\varphi(b),\varphi(a')\},\\
L(v)\setminus\{\varphi(a),\varphi(b),\varphi(u),\varphi(b')\},
\end{gather*}
respectively. These sets are nonempty since each list has at least eight colors. This ensures
properness, the inequalities $\varphi(a)\ne\varphi(v)$ and $\varphi(u)\ne\varphi(b)$ at the two 2-vertices, and the dynamic
condition at $a$ and $b$ by means of $a'$ and $b'$, respectively. The conditions at all remaining vertices
are unchanged. Thus we obtain a dynamic $L$-coloring of $G$, a contradiction.
\end{proof}

\paperfigure{01}{280.44bp}{Reducible configurations in Lemma~\ref{lem:struct}.}{fig:reducible}

Let $V_2=\{v\in V(G):d_G(v)=2\}$ and $W=V(G)\setminus V_2$. By Lemma~\ref{lem:struct}, $V_2$ is an independent
set and each vertex of $W$ has degree at least three. A vertex of $W$ is called \emph{normal} if it is not
adjacent to any vertex of $V_2$. Let $N_0$ denote the set of normal vertices of $G$. In particular,
$N_G(x)\subseteq W$ for every $x\in N_0$.

\begin{lemma}\label{lem:normal}
Every normal vertex of $G$ is a $6^+$-vertex.
\end{lemma}
\begin{proof}
Suppose to the contrary that there exists a normal $k$-vertex $v$, where $3\le k\le5$. Let
$N(v)=\{v_1,v_2,\ldots,v_k\}$ and consider the graph
\[
G'=G-\{vv_3,vv_4,\ldots,vv_k\}.
\]
By the minimality of $G$, $G'$ has a dynamic $L$-coloring $\varphi$. Since $d_{G'}(v)=2$, we have $\varphi(v_1)\ne\varphi(v_2)$
(see Fig.~\ref{fig:normal}). For $i\in\{1,2\}$, choose a vertex $v_i'\in N_G(v_i)\setminus\{v\}$. Recolor $v$ with a color in
\[
L(v)\setminus\{\varphi(v_1),\ldots,\varphi(v_k),\varphi(v_1'),\varphi(v_2')\}.
\]
Such a color exists because $k+2\le7$.

After restoring the deleted edges, the coloring is proper and $v$ still has two differently colored
neighbors. Moreover, $v_i$ sees two distinct colors on $v$ and $v_i'$ for $i=1,2$ (see Fig.~\ref{fig:inequalities}). For each
$i\in\{3,\ldots,k\}$, since $v$ is normal, we have $d_G(v_i)\ge3$ and hence $d_{G'}(v_i)\ge2$. The dynamic
condition at $v_i$ is therefore preserved when the edge $vv_i$ is restored. All other vertices are
unaffected by the recoloring. Consequently, the resultant coloring is a dynamic $L$-coloring of $G$,
a contradiction.
\end{proof}

\paperfigure{02}{281.76bp}{Reduction of a normal 5-vertex.}{fig:normal}
\paperfigure{03}{280.56bp}{Required color inequalities at $v$, $v_1$ and $v_2$.}{fig:inequalities}

\subsection{Construction of an auxiliary graph}
To prove Theorem~\ref{thm:main}, we construct a simple auxiliary graph on $W$. First define the graph $M$
with vertex set $W$ and edge set
\[
E(M)=E(G[W])\cup\{xy:N_G(u)=\{x,y\}\text{ for some }u\in V_2\}.
\]
Thus $M$ is obtained by suppressing the 2-vertices of $G$ and retaining only one edge between any
two vertices. As $G$ is simple and $V_2$ is independent, no loops arise. For each edge $xy\in E(M)$,
fix a representative route in the drawing of $G$: use the original edge $xy$ whenever it belongs to
$E(G)$; otherwise, choose one 2-path $xuy$ with $u\in V_2$ and use the two edges of this path (see
Fig.~\ref{fig:suppress}).

Any two distinct representative routes are edge-disjoint and have no common internal true
vertex. Indeed, a 2-vertex belongs to only one unordered pair of neighbors, and the original
edges of $G[W]$ are used only as single-edge routes. Moreover, the two edges of a representative
2-path cannot cross each other by the choice of the drawing of $G$.

\paperfigure{04}{281.04bp}{Suppression of 2-vertices with the same neighbors.}{fig:suppress}

By construction, a proper coloring of $M$ assigns distinct colors to the two neighbors of every
2-vertex of $G$. For normal vertices, let
\[
A=\{x\in N_0:E(M[N_G(x)])=\emptyset\}.
\]
If $x\in N_0\setminus A$, then two of its neighbors are adjacent in $M$, so the dynamic condition at $x$ is also
ensured by any proper coloring of $M$. For each $x\in A$, we shall select two distinct neighbors $p,q$
of $x$ and add the edge $pq$ to $M$ (see Fig.~\ref{fig:witness}). Such an added edge will be called a \emph{witness edge},
and $x$ will be called its center. The set of distinct witness edges is denoted by $B$.

\paperfigure{05}{280.8bp}{A witness edge $pq$ for a vertex $x\in A$.}{fig:witness}

Let $H$ be the simple graph with $V(H)=W$ and $E(H)=E(M)\cup B$. Since $x\in A$, the
endpoints of its witness edge are nonadjacent in $M$; in particular, $E(M)\cap B=\emptyset$. The choice
of $B$ is made precise below.

Let $G^\times$ denote the associated plane graph obtained from the fixed drawing of $G$ by replacing
each crossing with a new vertex of degree four. The vertices of $G$ are called true vertices of $G^\times$,
and the new vertices are called false vertices. Clearly, $d_{G^\times}(v)=d_G(v)$ for every true vertex
$v$, and each true vertex is adjacent to at most two false vertices. Furthermore, no two false
vertices are adjacent by 1-planarity. Since every crossing involves four distinct endpoints and $G$
is simple, $G^\times$ is also simple. We use $F(G^\times)$ to denote the set of faces of $G^\times$.

\paperfigure{06}{280.56bp}{A 2-IC-planar drawing and its associated plane graph.}{fig:plane}

For a face $f\in F(G^\times)$, let $d(f)$ denote the length of its boundary walk. We write
\[
f=[v_1v_2\cdots v_d],\qquad d=d(f),
\]
where $v_1,v_2,\ldots,v_d$ are the vertices of the boundary walk in cyclic order, with subscripts taken
modulo $d$. Since $G$ need not be 2-connected, vertices and edges may occur more than once on
a facial boundary. We distinguish these occurrences; in particular, each position $i$ specifies an
angle at $v_i$ between the two incident boundary edges.

We call the angle at position $i$ \emph{available} if $v_i\in A$ and both $v_{i-1}v_i$ and $v_iv_{i+1}$ are uncrossed
edges of $G$. In this case, $v_{i-1}$ and $v_{i+1}$ are distinct vertices of $W$. Indeed, $v_i$ is a normal vertex
of degree at least six, so the two edges delimiting its angle are distinct, and its neighbors are in
$W$. Also $v_{i-1}v_{i+1}\notin E(M)$ by the definition of $A$.

\paperfigure{07}{280.8bp}{Available angles at a 6-vertex with two crossed edges.}{fig:angles}

The next lemma shows that the available angles can be selected so as to avoid choosing all
positions of any facial boundary.

\begin{lemma}\label{lem:hall}
There exists a choice of one available angle at every vertex of $A$ such that at most
$d(f)-1$ angles are chosen on each face $f\in F(G^\times)$.
\end{lemma}
\begin{proof}
If $A=\emptyset$, the result is immediate. Let $x\in A$. By Lemma~\ref{lem:normal}, $d_G(x)\ge6$. Since $x$ is
incident with at most two crossed edges, at most four of its angles are incident with a crossed
edge. Each of the remaining angles is available. Hence $x$ has at least $d_G(x)-4\ge2$ available
angles, counted with multiplicity on facial boundaries.

Construct a bipartite graph $J$ with bipartition $(A,R)$, where $R$ consists of $d(f)-1$ distinct
copies of every face $f$ having an available angle. Join $x\in A$ to each copy of $f$ if and only if
there is an available angle at $x$ on the boundary of $f$ (see Fig.~\ref{fig:matching}).

For any subset $U\subseteq A$, let $F_U$ be the set of faces containing an available angle at some vertex
of $U$. Each vertex of $U$ has at least two available angles. As the boundary of a face $f$ has exactly
$d(f)$ positions, counting available angles gives
\[
2|U|\le\sum_{f\in F_U}d(f).
\]
The plane graph $G^\times$ is connected and loopless, and thus every face has degree at least two. In
particular, $d(f)-1\ge d(f)/2$ for every $f\in F_U$. By the definition of $J$,
\[
|N_J(U)|=\sum_{f\in F_U}(d(f)-1)\ge\frac12\sum_{f\in F_U}d(f)\ge|U|.
\]
It follows from Hall's marriage theorem that $J$ has a matching saturating $A$. For each $x\in A$,
choose an available angle at $x$ on the face corresponding to its matched vertex in $R$. Since there
are only $d(f)-1$ copies of each face $f$, the required bound follows.
\end{proof}

\paperfigure{08}{185.76bp}{The bipartite graph $J$ and a matching saturating $A$.}{fig:matching}

Fix a choice of angles as in Lemma~\ref{lem:hall}. For each chosen angle at position $i$ on $f$, include
the edge $v_{i-1}v_{i+1}$ in $B$. If the same edge arises from several chosen angles, retain exactly one of
those angles as its representative. Each edge of $B$ now has a unique representative center in $A$,
and distinct edges of $B$ have distinct representative centers.

\begin{lemma}\label{lem:witness}
The witness edges of $B$ can be drawn so that none crosses an original edge of $G$,
and two witness edges cross only if their representative positions are cyclically consecutive on
the same face of $G^\times$. Furthermore, the graph $Q$ with vertex set $B$, in which two vertices are
adjacent if and only if the corresponding witness edges cross, is a disjoint union of paths.
\end{lemma}
\begin{proof}
Regard the drawing of $G^\times$ as an embedding on the sphere. Choose a sufficiently small
regular neighborhood consisting of disjoint vertex disks and edge strips, with the strips attached
along disjoint arcs of the vertex disks.

The closure of each complementary region is a disk. Indeed, a regular neighborhood of a
spanning tree is a disk, and its complement on the sphere has disk closure. Add the remaining
edge strips successively. Each strip lies in a single complementary disk and joins two disjoint
arcs of its boundary, splitting that disk into two disks. The assertion follows by induction.

For each face $f=[v_1\cdots v_d]$, its complementary disk has $d$ corner arcs on its boundary,
corresponding to the $d$ positions of the facial walk. Even if $v_i=v_j$ for distinct positions $i,j$,
their corner arcs are distinct. Choose a port $p_i$ in the interior of the corner arc at position $i$ (see
Fig.~\ref{fig:corners}).

\paperfigure{09}{179.16bp}{Distinct corner arcs at a repeated facial vertex.}{fig:corners}

Identify the complementary disk with a round disk containing the ports $p_1,\ldots,p_d$ in cyclic
order on its boundary. For a retained angle at position $i$, draw the straight chord $c_i=p_{i-1}p_{i+1}$.
Two chords with four distinct endpoints cross in their interiors if and only if their endpoints
alternate in the cyclic order. The boundary interval from $p_{i-1}$ to $p_{i+1}$ through $p_i$ contains only
the port $p_i$. Thus, if a chord $c_j=p_{j-1}p_{j+1}$ crosses $c_i$, exactly one of $p_{j-1}$ and $p_{j+1}$ is $p_i$. It
follows that $j\equiv i-1$ or $j\equiv i+1\pmod d$ (see Fig.~\ref{fig:chords}). Coincident chords would represent the
same edge of $B$, so one of their representatives has already been discarded. Chords sharing a
port have no interior crossing.

\paperfigure{10}{262.92bp}{Short chords at consecutive and nonconsecutive positions.}{fig:chords}

For each port incident with more than one chord, choose a small neighborhood of the port
containing no other port or interior crossing. Truncate the incident chords within this neighborhood
and attach their ends to distinct nearby points on the same corner arc in the order in which
the chords meet the neighborhood boundary. These local extensions can be drawn disjointly
(see Fig.~\ref{fig:ports}). Carry the arcs back to the complementary disks of their respective faces, whose
interiors are pairwise disjoint.

\paperfigure{11}{280.8bp}{Separation of contacts at a common port.}{fig:ports}

Inside each true-vertex disk, draw radial arcs from the contacts and the ends of the incident
original edge strips to its center, where they meet only at the vertex (see Fig.~\ref{fig:disk}). This is
possible since the contacts and strip ends are distinct. Because the representative angles are
available, both endpoint ports of every witness edge belong to true vertices of $W$. Hence no
witness arc enters an edge strip or a false-vertex disk. We may preserve the original drawing
inside these disks and strips; in particular, no witness edge crosses an original edge of $G$. The
only crossings between witness edges are those inherited from the facial chords, which occur
only at consecutive representative positions on a common face.

For each face $f$, let $I_f$ be the set of positions of the retained representative angles. By
Lemma~\ref{lem:hall}, at least one position of $f$ is not in $I_f$. No 2-face has an available angle, since in the
simple plane graph $G^\times$ its boundary returns along the same edge. If $d(f)\ge3$, the graph joining
cyclically consecutive positions in $I_f$ is an induced subgraph of a cycle with at least one vertex
missing, and is thus a disjoint union of paths. Each witness edge has exactly one representative
position on one face. It follows that $Q$ is a subgraph of the disjoint union of these graphs over
all faces. Therefore, $Q$ is a disjoint union of paths.
\end{proof}

\paperfigure{12}{245.76bp}{Attachment of arcs inside a true-vertex disk.}{fig:disk}

\subsection{Sparsity of the auxiliary graph}
We shall show that $H$ is 7-degenerate. For any $S\subseteq W$, let $s=|S|$ and $r=|A\cap S|$. We estimate
separately the deletions needed to eliminate crossings between representative routes of $M[S]$
and crossings between witness edges of $H[S]$.

\begin{lemma}\label{lem:delete-witness}
At most $r/2$ witness edges of $H[S]$ need to be deleted to eliminate all crossings
between witness edges of $H[S]$.
\end{lemma}
\begin{proof}
Let $B_S=\{xy\in B:x,y\in S\}$, and let $Q_S=Q[B_S]$. By Lemma~\ref{lem:witness}, $Q_S$ is a disjoint
union of paths.

Suppose that two edges $b_i,b_j\in B_S$ cross. According to Lemma~\ref{lem:witness}, their
representative positions are consecutive on the same face. Without loss of generality, denote
these positions by $i$ and $i+1$ on a face $f=[v_1\cdots v_d]$. Then
\[
b_i=v_{i-1}v_{i+1},\qquad b_{i+1}=v_iv_{i+2}.
\]
Since both edges belong to $B_S$, we have $v_i,v_{i+1}\in S$. Also $v_i,v_{i+1}\in A$, as they are the centers
of the two edges (see Fig.~\ref{fig:centers}). Thus the representative center of every nonisolated vertex of $Q_S$
belongs to $A\cap S$.

\paperfigure{13}{208.44bp}{Centers of crossing witness edges in $H[S]$.}{fig:centers}

Distinct witness edges have distinct representative centers by the construction of $B$. Consequently,
the total number of nonisolated vertices of $Q_S$ is at most $r$. On each nontrivial path
component of $Q_S$ with $q$ vertices, choose the vertices in the even positions along the path. This
gives a vertex cover of size $\lfloor q/2\rfloor$, since every edge of the path joins two consecutive positions.
Taking the union of these covers over all nontrivial components gives a vertex cover $D$ of $Q_S$
with
\[
|D|\le\frac r2.
\]
Here isolated vertices do not need to be included in $D$. Deleting from $H[S]$ the witness edges
corresponding to the vertices of $D$ eliminates every crossing between witness edges, as no edge
remains in $Q_S-D$ (see Fig.~\ref{fig:cover}). This completes the proof.
\end{proof}

\paperfigure{14}{280.08bp}{A vertex cover of a path in the crossing graph.}{fig:cover}

\begin{lemma}\label{lem:original-crossings}
The number of original crossings between representative routes of $M[S]$ is at most
$s-r/2$.
\end{lemma}
\begin{proof}
Let $c$ be the number of crossings between the representative routes of the edges of $M[S]$.
We assign one unit of charge to each of these crossings and distribute half a unit to each of the
two crossed original edges. By Lemma~\ref{lem:struct}, no edge of $G$ joins two vertices of $V_2$. We redistribute
the charge of each crossed original edge to its endpoints as follows:
\begin{itemize}
\item If both endpoints are in $W$, each receives $1/4$.
\item If one endpoint is in $V_2$, the endpoint in $W$ receives $1/2$, and the endpoint in $V_2$ receives
no charge.
\end{itemize}
All recipients of charge belong to $S$, because the representative route of each edge of $M[S]$ has
its two endpoints in $S$ and any internal vertex is in $V_2$. The distribution preserves the total
charge $c$. Figure~\ref{fig:charge} illustrates the charge assigned at a crossing.

Since every original edge is crossed at most once and each vertex is incident with at most
two crossed edges, every vertex of $S\setminus A$ receives charge at most $2\times(1/2)=1$. For each vertex
$x\in A\cap S$, all its incident original edges have their other endpoints in $W$, since $x$ is normal.
Thus $x$ receives charge at most $2\times(1/4)=1/2$ (see Fig.~\ref{fig:max-charge}).

\paperfigure{15}{280.8bp}{Charge distribution at an original crossing.}{fig:charge}
\paperfigure{16}{280.08bp}{Maximum charge received at a vertex of $S$.}{fig:max-charge}

Summing the charge over $S$ gives
\[
c\le |S\setminus A|+\frac12|A\cap S|=(s-r)+\frac r2=s-\frac r2,
\]
as desired.
\end{proof}

\begin{lemma}\label{lem:degenerate}
For every $S\subseteq W$ with $|S|\ge3$,
\[
|E(H[S])|\le4|S|-6.
\]
Consequently, $H$ is 7-degenerate.
\end{lemma}
\begin{proof}
Recall that each edge of $M[S]$ is drawn along a fixed representative route. By Lemma~\ref{lem:original-crossings},
there are at most $s-r/2$ crossings between these routes. As long as a crossing between two
surviving routes remains, delete one of the corresponding edges of $M[S]$. Each deletion eliminates
at least one remaining crossing and creates no new crossing. Therefore, at most $s-r/2$ edges
of $M[S]$ need to be deleted to make the remaining routes pairwise noncrossing.

By Lemma~\ref{lem:delete-witness}, deleting at most $r/2$ witness edges eliminates all crossings between the
remaining witness edges of $H[S]$. Since the witness edges do not cross any original edge of $G$
by Lemma~\ref{lem:witness}, they do not cross the representative routes of $M[S]$. Moreover, $E(M)\cap B=\emptyset$.
Hence, after deleting these two sets of edges, whose total size is at most
\[
\left(s-\frac r2\right)+\frac r2=s,
\]
we obtain a graph with a crossing-free drawing on $S$.

In this drawing, the internal true vertex of any surviving 2-path belongs to $V_2$, and no other
surviving representative route or witness edge meets it. We regard the entire 2-path as a single
edge of the auxiliary graph. The resulting drawing is therefore a planar drawing of a simple
graph on $s$ vertices. For $s\ge3$, Euler's formula gives
\[
|E(H[S])|\le(3s-6)+\left(s-\frac r2\right)+\frac r2=4s-6.
\]
The two deletion bounds and the planar edge estimate are summarized in Fig.~\ref{fig:bound}.

\paperfigure{17}{280.92bp}{The planar edge bound for $H[S]$.}{fig:bound}

Consequently, for each $S\subseteq W$ with $s\ge3$, the average degree of $H[S]$ satisfies
\[
\frac{2|E(H[S])|}{s}\le8-\frac{12}{s}<8.
\]
Thus $H[S]$ contains a vertex of degree at most seven. If $1\le s\le2$, the same conclusion holds
since $H$ is simple. It follows that every nonempty induced subgraph of $H$ contains a $7^-$-vertex,
which proves that $H$ is 7-degenerate.
\end{proof}

\subsection{Extension of the coloring}
By Lemma~\ref{lem:degenerate}, $H$ is 7-degenerate. Successively deleting a vertex of degree at most seven and
coloring the vertices in the reverse order yields a proper $L$-coloring $\varphi$ of $H$, since $|L(v)|\ge8$ for
every $v\in W$. We shall extend $\varphi$ to a dynamic $L$-coloring of $G$.

Since $G[W]\subseteq M\subseteq H$, the restriction of $\varphi$ to $W$ is proper in $G$. By the construction of $M$
and $B$, each normal vertex has two neighbors that are adjacent in $H$ and hence have distinct
colors. Also, if $u\in V_2$ with $N_G(u)=\{x,y\}$, then $xy\in E(M)$, so $\varphi(x)\ne\varphi(y)$. Thus the
dynamic condition at all vertices of $N_0\cup V_2$ is already ensured, provided the coloring of $G$ is
proper.

For each $z\in W\setminus N_0$, fix a pair $P_z$ of distinct neighbors of $z$ containing at least one vertex
of $V_2$. Such a pair exists because $d_G(z)\ge3$ and $z$ has a neighbor in $V_2$. Color the vertices of
$V_2$ one by one in an arbitrary order. When coloring a 2-vertex $u$ with $N_G(u)=\{x,y\}$, forbid
the colors $\varphi(x)$ and $\varphi(y)$. For each $z\in\{x,y\}$ for which $u\in P_z$, additionally forbid the color
of the other member of $P_z$ if it is already colored. Thus at most four colors are forbidden. As
$|L(u)|\ge8$, an available color always exists (see Fig.~\ref{fig:extension}).

\paperfigure{18}{252.24bp}{Extension of the coloring at a 2-vertex.}{fig:extension}

Since $V_2$ is independent, the resulting coloring of $G$ is proper. For any $z\in W\setminus N_0$, if just
one member of $P_z$ belongs to $V_2$, its color differs from that of the other member by construction.
If both members belong to $V_2$, the one colored later avoids the color of the one colored earlier.
Hence every vertex of $W\setminus N_0$ has two differently colored neighbors. This gives a dynamic
$L$-coloring of $G$, a contradiction. The proof of Theorem~\ref{thm:main} is complete.

\section{Concluding remarks}
Theorem~\ref{thm:main} and the sharp example of Hu et al.~\cite{hu2025} imply that
\[
6\le\max_{G\in\mathcal C_2}\chi_d(G)\le\max_{G\in\mathcal C_2}\chi_{dl}(G)\le8.
\]
It remains to determine the exact values of these two maxima.

\end{document}